\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.8in,bottom=.7in]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs}
\graphicspath{{figures/}}
\usepackage[font=small,tableposition=top]{caption}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={How Sparse Can a Wormhole Be?},
  pdfauthor={Charles C. Norton},
  pdfsubject={Messages through traversable wormholes in sparse Sachdev-Ye-Kitaev models},
  pdfkeywords={Sachdev-Ye-Kitaev model, traversable wormhole, teleportation by size, size winding, sparse Hamiltonian, Majorana fermions, exact simulation}
}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{1.4ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother

\title{How Sparse Can a Wormhole Be?}
\author{Charles C. Norton}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Two entangled black holes can be connected by a wormhole, and a message can cross it if both sides are coupled. Quantum processors can carry out this process with the Sachdev--Ye--Kitaev model, in which every group of four fermions interacts. For 30 fermions on each side this model has 27,405 terms, far too many for an experiment. Sparse models keep only a few terms for each fermion. We determine by exact calculation how few are enough. If the terms are drawn so that every fermion appears in the same number of them, and all are equally strong, one term per fermion suffices: a model with 30 terms carries the message at the same time and by operators of the same size as the full model, and the message is only 5 to 10\,\% stronger. If the terms are drawn without this condition, two to four per fermion are needed for the same sizes, and about eight if their strengths are random as well, because the interactions are then stronger for some fermions than for others. The variance of this strength determines most of the effect. One term per fermion is also the minimum for chaotic energy levels, since with fewer terms a large system has additional conserved quantities. The strength of the message alone is a misleading test. It is greatest in the sparsest model, in which the fermions fall into separate groups of four and nothing spreads. The sign of the coupling reveals the difference. In the full model and in the sparse model with one term per fermion the message is about twice as strong for one sign as for the other, while in separate groups it is equally strong for both. For 30 fermions the time evolution of the whole protocol requires 351 rotations instead of 328,851.
\end{abstract}

\section{Introduction}

Two entangled black holes can be described as the two ends of a wormhole~\cite{maldacena2013}. Nothing can cross it, because it closes too fast. Gao, Jafferis and Wall found that it opens if both sides are coupled with the right sign~\cite{gao2017}. A message that falls into one black hole then comes out of the other~\cite{maldacena2017}. In systems of many particles that have a dual description in gravity the same process is a form of teleportation~\cite{gao2021,brown2023,nezami2023,schuster2022}, and it has been carried out on quantum processors~\cite{jafferis2022,byun2026,byun2026b}.

The system in all of these experiments is the Sachdev--Ye--Kitaev (SYK) model~\cite{sachdev1993,kitaev2015,maldacena2016}. It consists of $N$ Majorana fermions, and every group of four of them interacts with a random strength. For $N=30$ there are 27,405 such terms. A quantum circuit needs gates for each of them, which is far more than today's processors can carry out. Sparse versions of the model keep only $kN$ terms, which is $k$ terms for each fermion~\cite{xu2020,garcia2021}. The first experiment used seven fermions on each side and five terms, which were found by machine learning~\cite{jafferis2022}. These terms commute with each other, and whether such a model can represent a wormhole has been disputed~\cite{kobrin2023,jafferis2023}. Later experiments used eight fermions and ten terms~\cite{byun2026,byun2026b}. With only six terms the signal depended strongly on the choice of the terms~\cite{byun2026}.

How small may $k$ be? Most answers so far come from other properties of the model. The energy levels of sparse models can follow the statistics of random matrices from $k\approx1$ on, if every fermion appears in the same number of terms~\cite{garcia2021}. If the terms are drawn at random, neighboring levels do so only from $k\approx2.3$ on and distant ones from $k\approx8.7$ on~\cite{orman2025}. The thermodynamics suggests that fewer than four are enough~\cite{xu2020}, and the Lyapunov exponent, which describes how fast the interactions spread information~\cite{caceres2023}, hardly depends on $k$ above three~\cite{garcia2024}. If all terms have the same strength and only their signs are random, fewer are needed~\cite{tezuka2023}. Byun et al.\ concluded from the energy levels of 14 to 20 fermions that about three terms per fermion are then enough, compared with nine to twelve for random strengths~\cite{byun2026}.

Two studies treat copies of the model that are coupled permanently. C\'aceres et al.\ used models in which every fermion appears in the same number of terms and chose $k=4$~\cite{caceres2021}. Dubey deleted terms at random and found that the strength of the signal changes by only about 1\,\% if 98\,\% of them are missing~\cite{dubey2026}. The strength alone therefore says little about how the signal is carried. In the experiment with ten terms these were chosen by the statistics of the energy levels, and the message behaves in a similar way for up to 20 fermions~\cite{byun2026}. How few terms are needed to carry the message in the same way as the full model has not been determined, as far as we know.

We answer this by an exact calculation for up to 30 fermions on each side, which is a system of 60 fermions or 30 qubits. We vary the number of terms from $k=1/4$ to 8 and compare four ways to choose them. What matters most is that all fermions take part equally.

\section{The message}\label{sec:message}

\paragraph{Models.} The Hamiltonian of one side is
\begin{equation}\label{eq:model}
H=\sum_{a}J_a\,\psi_{i_a}\psi_{j_a}\psi_{k_a}\psi_{l_a},\qquad \{\psi_i,\psi_j\}=\delta_{ij}.
\end{equation}
In the full model the sum contains all $\binom N4$ groups of four fermions, and the strengths $J_a$ are independent normal numbers with the variance $6J^2/N^3$. A sparse model contains $kN$ groups. We multiply the variance by $\binom N4/(kN)$, so that the energy scale $J$ is the same for all models. It is set to one. We compare four kinds of sparse models:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & groups of four & strengths\\
\midrule
random & drawn at random & normal numbers\\
binary & drawn at random & equal, with random signs\\
even & every fermion in exactly $4k$ groups & normal numbers\\
regular & every fermion in exactly $4k$ groups & equal, with random signs\\
\bottomrule
\end{tabular}
\end{center}
Models in which every fermion appears in the same number of terms have been used since the first papers on the sparse model~\cite{xu2020,garcia2021}, and equal strengths were introduced by Tezuka et al.~\cite{tezuka2023}. In a random model with $k=1$ a fermion appears in four terms on average, but some appear in eight and, with $N=30$, one in 73 in none.

\paragraph{Protocol.} Two copies of the same model, left and right, start in the thermofield double state
\begin{equation}
|\mathrm{TFD}\rangle=\frac1{\sqrt Z}\sum_n e^{-\beta E_n/2}\,|n\rangle_L|\bar n\rangle_R ,
\end{equation}
in which each side alone is in thermal equilibrium at the temperature $1/\beta$. At the time $-t$ a fermion $\psi_L$ is inserted on the left. By the time zero the interactions have spread it over many fermions. Then both sides are coupled for a moment by $e^{i\mu V}$ with $V=\sum_j i\psi_{L,j}\psi_{R,j}$, and at the time $t$ the fermion $\psi_R$ is read out on the right. The message is
\begin{equation}\label{eq:message}
M(\mu)=\langle\{e^{-i\mu V}\psi_R(t)\,e^{i\mu V},\;\psi_L(-t)\}\rangle .
\end{equation}
It measures how much the insertion on the left changes the reading on the right. Without the coupling it is zero, and its absolute value is at most one. Here $\psi_L=\sum_ja_j\psi_{L,j}$ and $\psi_R=\sum_ja_j\psi_{R,j}$ with random signs $a_j=\pm1/\sqrt N$, which gives the average over all fermions. The strength of the message is the largest absolute value of $M$ over all $\mu$, after averaging over many models.

\paragraph{Sizes.} The operator that carries the message is a sum $\psi(-t)\,\rho^{1/2}=\sum_Ac_A\Gamma_A$ over products $\Gamma_A$ of Majorana fermions, where $\rho$ is the thermal state of one side. Its size distribution $P(s)$ is the sum of $|c_A|^2$ over the products of $s$ fermions~\cite{roberts2018,qi2019}. While the message spreads, $P(s)$ moves to larger $s$. The coupling multiplies each product by $e^{i\mu s}$. In a wormhole the phase of $c_A^2$ grows in proportion to $s$, which is called size winding. The coupling then cancels the phases, and the message appears on the right~\cite{brown2023}. Chaotic systems without a known dual description can show this phase as well~\cite{perugu2026}. The sizes thus show whether a sparse model carries the message in the same way as the full one. We measure the difference by
\begin{equation}\label{eq:apart}
D=\tfrac12\sum_s\bigl|P(s)-P_{\rm full}(s)\bigr| ,
\end{equation}
which is zero for equal distributions and one for distributions without overlap.

\section{The calculation}\label{sec:calculation}

A state of both sides is a matrix on one side. For $N=30$ the matrices have $2^{15}$ rows and columns. We calculate $e^{-iHt}$ and $e^{-\beta H/2}$ from Taylor series by matrix multiplication in single precision on one graphics card. A Walsh--Hadamard transform converts an operator into its coefficients $c_A$, from which we obtain the sizes. We split $\rho^{1/2}$ into parts of equal size and calculate the overlap of each part with the message, resolved by the size $s'$ of the message. The correlation between both sides is then a sum $\sum J(s,s')\,e^{i\mu(s'-s)}$, and a single calculation yields the message for every $\mu$.

The results are exact for each model except for rounding. For six fermions on each side they agree within $7\times10^{-7}$ with a calculation in the complete space of both sides. For 24 and more fermions the matrix products read their factors with only ten bits after the point. We therefore repeated the full model and sparse models with $k=1$ for 24 and 30 fermions with higher precision, and with a complete diagonalization of $H$ in place of the Taylor series. The message and the size distributions agree within $10^{-3}$.

We use the temperatures $\beta J=4$, 8 and 16 and the times $Jt=3.5$, 4 and 4.5, respectively, close to those at which the message of the full model is largest. Table~\ref{tab:models} lists the numbers of models. The statistical errors follow from the scatter of the models. For 28 and 30 fermions we take the scatter from the models with 24, of which we have more. There the largest message varies from one model to the next by 0.7, 2 and 6\,\% at the three temperatures for the regular models with $k=1$, and by about 1\,\% for the full model, so that a few models are enough.

\begin{table}[t]
\centering
\caption{Numbers of models for each kind and each value of $k$.}\label{tab:models}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
fermions on each side & 16 & 20 & 24 & 28 & 30\\
\midrule
full model & 60 & 40 & 20 & 4 & 2\\
regular and random, $k\ge1$ & 600 & 400 & 200 & 12 & 4\\
all other kinds and $k$ & 102 & 100 & 60 & 12 & 4\\
\bottomrule
\end{tabular}
\end{table}

\section{Results}\label{sec:results}

\paragraph{One term per fermion.} Figure~\ref{fig:message} compares the full model with 30 fermions on each side, which has 27,405 terms, with sparse models that have 30. In the regular models the message depends on the coupling in the same way as in the full model and is largest at the same $\mu$. At $\beta J=8$ it is 9(1)\,\% stronger. The operators that carry it have the same sizes, and the two distributions differ by only $D=0.04$. In both models the message is strongest at $Jt=4$. With 24 fermions it is strongest at $Jt=4.2$ for $\beta J=4$ and at 3.7 for $\beta J=8$, again in both models. In the random models, which have just as many terms, the operators remain 23(4)\,\% smaller, $D$ is 0.26(5), and the message fades early.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{message.pdf}
\caption{The message through the full model and through sparse models with one term per fermion, at $\beta J=8$. (a)~The message against the coupling for 30 fermions on each side at the time $Jt=4$. It is strongest for negative $\mu$, for which the coupling opens the wormhole. (b)~Sizes of the operators that carry the message, for the same models. (c)~Largest message against the time, for the same models.}\label{fig:message}
\end{figure}

\paragraph{How many terms?} Figure~\ref{fig:few}a shows the distance from the full model for 24 fermions on each side, where we have the most models, and Table~\ref{tab:kinds} lists the results. In regular models $D$ falls from 0.28 at $k=1/4$ to 0.08 at $k=1/2$, 0.04 at $k=1$ and 0.01 at $k=4$. Random models reach 0.06 only at $k=4$. A regular model with three terms for every four fermions, where $D$ is 0.05, is thus closer to the full model than a random one with sixteen. If the terms are drawn at random but equally strong, fewer are needed: binary models with $k=2$ have the same $D$ as regular ones with $k=1$.

The step between $k=1/4$ and $k=1/2$ has a simple reason. At $k=1/4$ every fermion appears in exactly one term, and the system consists of separate groups of four. At $k=1/2$ every fermion belongs to two groups, and in each of our models this connects all fermions.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{few.pdf}
\caption{Four kinds of sparse models with 24 fermions on each side. (a)~Distance $D$ from the full model against the number of terms per fermion, at $\beta J=8$. (b)~Deficit of the mean size of the message, compared with the full model, against the unevenness $v$ for all models with $k\ge1$. Open symbols: $\beta J=4$, large filled symbols: 8, small filled symbols: 16. The line is a fit of $av-bv^2$ to the random models alone.}\label{fig:few}
\end{figure}

\begin{table}[t]
\centering
\caption{Sparse models with 24 fermions on each side, compared with the full model: largest message and mean size, both divided by the value of the full model, and distance $D$ of the size distributions. Numbers in parentheses are the statistical errors of the last digit. The error of $D$ is at most 0.003 for the regular, 0.009 for the binary and 0.017 for the other models.}\label{tab:kinds}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
 & & \multicolumn{3}{c}{message} & \multicolumn{3}{c}{mean size} & \multicolumn{3}{c}{distance $D$}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}\cmidrule(l){9-11}
 & $k$ & $\beta J=4$ & 8 & 16 & 4 & 8 & 16 & 4 & 8 & 16\\
\midrule
regular & 1/2 & 1.123(3) & 1.256(8) & 1.46(2) & 0.970(3) & 1.034(2) & 1.049(3) & 0.082 & 0.080 & 0.103\\
 & 1 & 1.060(3) & 1.110(3) & 1.153(6) & 0.993(2) & 1.020(2) & 1.026(1) & 0.032 & 0.037 & 0.048\\
 & 2 & 1.028(2) & 1.050(3) & 1.055(4) & 0.996(2) & 1.010(2) & 1.014(1) & 0.014 & 0.018 & 0.024\\
 & 4 & 1.015(2) & 1.026(2) & 1.029(3) & 0.998(2) & 1.004(2) & 1.006(1) & 0.006 & 0.008 & 0.011\\
\addlinespace[3pt]
binary & 1/2 & 0.878(7) & 0.895(10) & 1.040(14) & 0.858(5) & 0.858(6) & 0.850(7) & 0.129 & 0.150 & 0.207\\
 & 1 & 0.935(5) & 0.940(6) & 0.997(8) & 0.925(3) & 0.927(4) & 0.930(4) & 0.066 & 0.077 & 0.100\\
 & 2 & 0.964(3) & 0.966(4) & 0.987(5) & 0.959(3) & 0.962(2) & 0.967(2) & 0.035 & 0.040 & 0.047\\
 & 4 & 0.979(3) & 0.978(3) & 0.988(4) & 0.978(3) & 0.980(2) & 0.983(1) & 0.019 & 0.021 & 0.025\\
\addlinespace[3pt]
even & 1/2 & 0.890(12) & 1.059(18) & 1.52(4) & 0.770(18) & 0.825(16) & 0.861(12) & 0.215 & 0.200 & 0.196\\
 & 1 & 0.926(7) & 1.011(14) & 1.21(3) & 0.846(17) & 0.878(13) & 0.902(9) & 0.147 & 0.136 & 0.125\\
 & 2 & 0.957(6) & 0.993(11) & 1.074(18) & 0.921(12) & 0.939(8) & 0.952(6) & 0.074 & 0.071 & 0.063\\
 & 4 & 0.975(3) & 0.994(7) & 1.027(11) & 0.952(10) & 0.964(6) & 0.973(4) & 0.045 & 0.042 & 0.036\\
\addlinespace[3pt]
random & 1/2 & 0.772(14) & 0.88(2) & 1.26(4) & 0.674(16) & 0.693(13) & 0.707(11) & 0.308 & 0.338 & 0.358\\
 & 1 & 0.824(5) & 0.872(8) & 1.063(14) & 0.804(9) & 0.812(6) & 0.824(5) & 0.182 & 0.203 & 0.228\\
 & 2 & 0.899(4) & 0.918(7) & 1.007(10) & 0.889(7) & 0.896(5) & 0.907(4) & 0.101 & 0.113 & 0.127\\
 & 4 & 0.941(3) & 0.947(5) & 0.986(7) & 0.942(6) & 0.945(4) & 0.952(3) & 0.052 & 0.060 & 0.067\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Three further tests.} The distance $D$ compares the sizes at one moment, and a part of every size belongs to the thermal state. We therefore tested the models in three other ways (Table~\ref{tab:tests}). The first is the growth of the mean size between the time zero and the arrival of the message, which measures the spreading alone. The second is the winding: the phase of the sum $Q(s)$ of $c_A^2$ over the products of $s$ fermions grows with $s$, and we determine how fast with a straight line through all sizes that carry more than 2\,\% of the weight. The third is the sign of the coupling. A wormhole opens for only one sign, and the experiments look for this difference~\cite{jafferis2022,byun2026,byun2026b}. We compare the largest message for negative and for positive $\mu$, with $|\mu|<\pi/2$.

Regular models with $k=1$ pass all three tests. The message grows by 96 to 98\,\% of the growth in the full model, its phase turns nearly as fast, and the sign of the coupling matters as much. In random models with $k=1$ the message reaches only about two thirds of the growth and half of the phase. Even random models with $k=8$ do not surpass the regular ones with $k=1$ in any of these tests, and binary models need $k=4$ to come as close. For 30 fermions the results are the same: in regular models with $k=1$ the message grows by 96 to 97\,\% of the growth in the full model, and the ratios of the signs are 2.00, 2.38 and 2.29 instead of 2.05, 2.42 and 2.37.

\paragraph{A control.} Evenness and equal strengths are not sufficient if the terms follow a special pattern. We divide the fermions into $N/2$ fixed pairs, let every term consist of two pairs, and choose the terms evenly and with equal strengths as before. All terms then commute with each other. In these models the message grows by only 77, 55 and 42\,\% of the growth in the full model, and the ratio of the signs falls to 1.5, 1.4 and 1.2. The sign alone is not a sufficient test either. The model of the first experiment was found by a search for this behavior and shows it, although its terms commute~\cite{jafferis2022,kobrin2023}.

\paragraph{Why one?} The distance $D$ falls smoothly with $k$ and does not single out a value. Conserved quantities do. A product of fermions commutes with a term if the two have an even number of fermions in common. This is one condition for every term, so that at least $(1-k)N$ independent products commute with the whole Hamiltonian. One of them is the parity, the product of all fermions. At $k<1$ a large system has more, and Garc\'ia-Garc\'ia et al.\ observed the degeneracies that they cause~\cite{garcia2021}. In our regular models with 24 fermions, 13 independent products are conserved at $k=1/2$ and 6 or 7 at $k=3/4$. At $k=1$ there are one to four, and from $k=3/2$ on only the parity remains. One term per fermion is thus the smallest number at which a model can be free of additional conserved products. About 30\,\% of the regular models with $k=1$ are, for 16 as well as for 100 fermions, so that a few attempts are enough to find one.

The energy levels of these models are chaotic. For 24 fermions the mean ratio of neighboring level spacings is 0.532(1), as in the full model, and for random matrices it is 0.531~\cite{atas2013}. In random models with $k=1$ that conserve only the parity it is 0.43(2). To test longer distances we count the levels in windows of $L$ mean spacings. The variance of this number agrees with that of random matrices within 5\,\% up to $L=20$. At $L=50$ it is 27\,\% larger. From $k=3/2$ on it agrees within 4\,\% up to $L=100$, like that of the full model. In random models with $k=2$ it is 2.6 times as large at $L=50$, and only with $k=8$ do they reach $L=100$.

The message itself is not sensitive to a few additional conserved products: in regular models with $k=1$ it is the same whether one, two or three products are conserved.

\begin{table}[t]
\centering
\caption{Three further tests with 24 fermions on each side: growth of the mean size since the time zero, growth of the phase of $Q(s)$ for every further fermion, and largest message for negative $\mu$ divided by that for positive $\mu$. The control models, whose terms all commute, are described in the text. A dash means that the phase does not follow a straight line. The statistical errors are at most 0.07, 0.003 and 0.05.}\label{tab:tests}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
 & & \multicolumn{3}{c}{growth of the size} & \multicolumn{3}{c}{phase per fermion} & \multicolumn{3}{c}{ratio of the signs}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}\cmidrule(l){9-11}
 & $k$ & $\beta J=4$ & 8 & 16 & 4 & 8 & 16 & 4 & 8 & 16\\
\midrule
full &  & 3.49 & 2.98 & 2.14 & 0.171 & 0.210 & 0.224 & 1.88 & 2.15 & 2.08\\
\addlinespace[3pt]
regular & 1 & 3.36 & 2.92 & 2.10 & 0.171 & 0.206 & 0.204 & 1.85 & 2.15 & 2.06\\
 & 1/2 & 3.07 & 2.69 & 2.00 & 0.161 & 0.196 & 0.201 & 1.72 & 2.04 & 2.02\\
 & 1/4 & 1.42 & 0.65 & 0.10 & -- & -- & -- & 1.00 & 1.00 & 1.00\\
\addlinespace[3pt]
binary & 1 & 3.05 & 2.56 & 1.85 & 0.144 & 0.165 & 0.173 & 1.74 & 1.91 & 1.73\\
 & 2 & 3.24 & 2.75 & 1.98 & 0.157 & 0.184 & 0.196 & 1.81 & 2.03 & 1.94\\
 & 4 & 3.36 & 2.86 & 2.05 & 0.163 & 0.198 & 0.208 & 1.85 & 2.09 & 2.00\\
\addlinespace[3pt]
random & 1 & 2.41 & 1.99 & 1.46 & 0.094 & 0.107 & 0.098 & 1.51 & 1.60 & 1.22\\
 & 4 & 3.11 & 2.63 & 1.90 & 0.147 & 0.173 & 0.186 & 1.77 & 1.97 & 1.89\\
 & 8 & 3.30 & 2.82 & 2.03 & 0.159 & 0.193 & 0.204 & 1.83 & 2.07 & 1.99\\
\addlinespace[3pt]
commuting & 1 & 2.69 & 1.65 & 0.89 & -- & -- & -- & 1.54 & 1.42 & 1.16\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Why evenness matters.} The interactions of fermion $j$ have the total strength $g_j=\sum_{a\ni j}J_a^2$, which sets the rate at which it passes on the message. In the full model $g_j$ is almost the same for all fermions, because each of them takes part in thousands of terms. In a sparse model it can vary from fermion to fermion. We call its relative variance
\begin{equation}
v=\frac{\langle g_j^2\rangle-\langle g_j\rangle^2}{\langle g_j\rangle^2}
\end{equation}
the unevenness of the model. In a regular model it is zero. For the other kinds its mean follows from counting the terms that two fermions have in common. If $kN$ is small compared with $\binom N4$,
\begin{equation}
v_{\rm binary}=\frac{1-4/N}{4k},\qquad v_{\rm even}=\frac{N-4}{2(kN+2)},\qquad v_{\rm random}=\tfrac32\,v_{\rm even} .
\end{equation}
In a binary model only the number of terms of a fermion varies, in an even model only their strength, and in a random model both.

The growth of the message slows down when its mean size approaches half the number of all fermions, the value for an operator that has spread completely. A fermion with strong interactions therefore gains less than a fermion with weak interactions loses, and the average message remains smaller. As long as $v$ is small, the deficit should be proportional to $v$. We fitted the curve $av-bv^2$ to the random models alone and used the other two kinds as a test. At $k=1$ the curve predicts deficits of 7.1\,\% for binary and 12.6\,\% for even models. The calculation yields 7.3(4)\,\% and 12.2(13)\,\% at $\beta J=8$. Figure~\ref{fig:few}b shows all models with at least one term per fermion. They lie close to the curve, so that the variance alone explains most of the differences between the four kinds. At the lowest temperature the even models fall below it: uneven strengths then slow the growth less than uneven numbers of terms.

The unevenness thus explains the order of the four kinds in Fig.~\ref{fig:few}a, and also how many terms each of them needs. Random models with $k=6$ to 8 and binary models with $k=2$ have the same distance $D$ as regular ones with $k=1$, and in both cases $v$ is about 0.1. For the random models this number of terms is similar to the value of 8.7 from which on their energy levels agree with those of the full model~\cite{orman2025}. The speed of the growth is less sensitive. From $k=3$ on, where the Lyapunov exponent hardly depends on the sparsity~\cite{garcia2024}, the deficit of the random models is at most 8\,\%.

\paragraph{A misleading test.} In the regular models the message is stronger than in the full one. The excess is inversely proportional to the number of terms. With 24 fermions it is about 6\,\% divided by $k$ at $\beta J=4$ and 11\,\% divided by $k$ at 8. At $k=1/4$, where the system consists of separate groups of four, the message reaches 1.4, 1.9 and 3.0 times its strength in the full model at the three temperatures. For such a group the message can be calculated by hand. Apart from a common sign it is
\begin{equation}\label{eq:group}
M(\mu)=\cos^2\!\varphi\,\sin\mu+\sin^2\!\varphi\,\sin3\mu,\qquad \varphi=\tfrac12|J_a|t ,
\end{equation}
at every temperature. The program reproduces this formula within $3\times10^{-7}$ for 16 fermions. The winding is perfect as well, in the sense that all $c_A^2$ with the same size have the same phase. Nothing has spread, however, because no operator can leave its group. Models whose terms all commute are known to show such features: Kobrin et al.\ found perfect winding in small models of this kind, but not in the larger ones that they examined~\cite{kobrin2023}, and Gao found nearly perfect winding at high temperatures even in very large ones~\cite{gao2024}. In separate groups it is perfect at any size.

Neither a strong message nor perfect winding thus proves that a model behaves like the full one. The other tests reveal the difference. In separate groups the message grows by only 41, 22 and 5\,\% of the growth in the full model, and by Eq.~(\ref{eq:group}) it is equally strong for both signs.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{sizes.pdf}
\caption{Largest message in sparse models, divided by that of the full model, for systems of different size at the three temperatures. The horizontal axis is linear in $1/N$.}\label{fig:sizes}
\end{figure}

\paragraph{Larger systems.} Figure~\ref{fig:sizes} shows how the results depend on the number of fermions. In regular models with $k=1$ the excess of the message remains at 5 to 6\,\% for $\beta J=4$. At the lower temperatures it falls with the size of the system, from 13 to 9(1)\,\% and from 21 to 10(4)\,\% between 16 and 30 fermions. The distance $D$ stays at 0.04. At every size between 16 and 30 the message thus needs the same number of terms per fermion, whereas the full model has about $N^3/24$ of them.

\section{What an experiment needs}\label{sec:experiment}

Three rules follow for the choice of a model. Every fermion should appear in the same number of terms, all terms should have the same strength, and no product of fermions except the parity should be conserved, which can be checked by solving $kN$ linear equations modulo two. The message should then be judged by its sizes and by its dependence on the sign of the coupling, not by its strength alone. The experiments with eight fermions and ten terms~\cite{byun2026,byun2026b} already follow the last two rules and come close to the first: six fermions appear in five terms, one in four and one in six. This model has the unevenness $v=0.01$, whereas ten terms drawn at random have 0.09 on average.

The protocol contains three time evolutions: backward and forward on the left, where the message is inserted, and forward on the right. A quantum processor divides each of them into $r$ steps and each step into rotations about single terms. We repeated the calculation for regular models with $k=1$ and this kind of evolution, with steps that are symmetric in time. Two steps are enough for a good approximation. They change the message by less than 2\,\% for up to 24 fermions and weaken it by 2, 3 and 6\,\% at the three temperatures for 30. The sizes then stay within $D=0.02$ of the exact evolution, the growth is 5\,\% smaller, and the ratio of the signs changes by at most 3\,\%. With three steps the message changes by less than 1\,\%, and the other deviations are halved. A single step is not enough: with 30 fermions it weakens the message by 29 to 66\,\%. The deviations grow with the size of the system, so that larger ones will need more steps.

An evolution with two steps takes $4(kN-1)+1$ rotations. For $N=30$ and $k=1$ this gives 117, and 351 for the whole protocol. The full model would take 328,851 with the same number of steps. In the Jordan--Wigner representation a rotation about a product of $w$ Pauli operators requires $2(w-1)$ gates between two qubits. We number the fermions by simulated annealing in such a way that the products become short. The average is then 6.5 gates for each rotation, and the three evolutions take about 2,300 gates between two qubits that can be any distance apart. The trapped-ion processor Helios connects any two of its 98 qubits with an average infidelity of 0.08\,\%~\cite{ransford2025}. About one run in ten would then be free of gate errors. For a random model with $k=8.7$ and 30 fermions Jha estimated about 2,500 gates for a single step of first order~\cite{jha2025}. For a regular model with $k=1$ such a step takes about 200. The preparation of the initial state adds to this number. Variational circuits can prepare it in layers that alternate between the two Hamiltonians and the coupling $V$~\cite{wu2019,su2021}. For $N=30$ and $k=1$ the Hamiltonians take about 400 gates in each layer. The experiments with eight fermions used 29 and 36 gates for the initial state and between 107 and 282 in total~\cite{byun2026,byun2026b}.

\section{Conclusions}

One term per fermion is enough for the message of a traversable wormhole, if every fermion takes part equally. With 30 fermions on each side, 30 terms of equal strength carry the message like the 27,405 terms of the full model: at the same time, at the same coupling and by operators of the same size. It is 5 to 10\,\% stronger. Its growth and its dependence on the sign of the coupling agree with the full model within 4\,\%, and its phase within 11\,\%. One is also the smallest number of terms per fermion at which a model can be free of additional conserved products, and then its energy levels are those of a chaotic system. Even with 15 terms, half a term per fermion, the sizes stay within $D=0.11$ of this full model, although the message is then up to 39\,\% too strong and 16 independent products are conserved. At a quarter the system falls apart.

If the terms are drawn at random, two to four times as many are needed, and about eight times as many if their strengths are random as well, because some fermions then interact more strongly than others. The message grows more slowly, and the variance of this strength explains most of the effect. It can be calculated for any proposed model before the model is run.

Between 16 and 30 fermions the necessary number of terms per fermion does not grow. The time evolution with 30 fermions on each side therefore requires a few thousand gates instead of a few million.

\section*{Data availability}

The results for all models and the program are available at \url{https://huggingface.co/datasets/phanerozoic/sparse-wormholes}. The programs and the values shown in the figures and tables accompany this article in the folder \texttt{anc/}.

\end{document}